\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\LL}{\Lambda}
\newcommand{\R}{\mathbb R}
\newcommand{\hh}{\widehat H}

\title{Incremental Gradient Descent with Few Epochs:\\ the Order of the Error for Strongly Convex Components}
\hypersetup{pdftitle={Incremental Gradient Descent with Few Epochs: the Order of the Error for Strongly Convex Components},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Incremental gradient descent minimizes an average $F$ of $n$ functions by taking one gradient step for each function in a fixed order, epoch after epoch. Let the functions be $\mu$-strongly convex and $L$-smooth with gradients of norm at most $G$ at the minimizer of $F$, and let $\kappa=L/\mu$. For a constant step size and $\sqrt\kappa\le K\le\kappa$ epochs, the known lower bound for the worst-case error is of order $(LG^2/\mu^2)\,\kappa^2/K^4$, and the known upper bound is of order $(LG^2/\mu^2)\,\kappa/K^2$ up to logarithms.
We prove that the lower bound is the correct order up to logarithms. The upper bound holds for the last iterate, for every fixed order and in every dimension.
For starts far from the minimizer we show that the fourth power of a logarithm in the bound is necessary.
For orders that change between epochs we prove the same rate for averages of the iterates.
The proof bounds the Bregman divergences of the components along the periodic orbit of the method, and not the distance of this orbit from the minimizer.
\end{abstract}

\section{Introduction}

Let $f_1,\dots,f_n$ be $\mu$-strongly convex and $L$-smooth functions on $\R^d$ with $n\ge2$, let $F=\frac1n\sum_if_i$ have the minimizer $x^*$, and let $\kappa=L/\mu$. We assume $|\nabla f_i(x^*)|\le G$ for all $i$, with $G>0$. Incremental gradient descent starts at $x_0$ and takes in each epoch the steps
\[x\leftarrow x-\eta\nabla f_i(x),\qquad i=1,\dots,n,\]
in a fixed order and with a constant step size $\eta$. Let $x^K$ be the point after $K$ epochs and $D=|x_0-x^*|$.

For many epochs, $K\ge\kappa$, the worst-case error $F(x^K)-F(x^*)$ is of order $LG^2/(\mu^2K^2)$ up to logarithms. The case of few epochs, $K\le\kappa$, was studied in \cite{KCY}. For strongly convex components it is shown there that every constant step size can leave an error of order
\[\frac{LG^2}{\mu^2}\min\Bigl\{1,\frac{\kappa^2}{K^4}\Bigr\}\qquad(K\le\kappa/(16\pi)).\]
An upper bound of order $L^2G^2/(\mu^3K^2)=(LG^2/\mu^2)\,\kappa/K^2$, up to logarithms, follows from \cite{MKR}, as restated in \cite{KCY}. The two agree only for $K$ of order $\sqrt\kappa$.

\begin{theorem}[fixed order]\label{thm:fixed}
Let $\sqrt\kappa\le K\le\kappa$, put $\LL=\max\{1,\ln((1+\mu D/G)K^2/\kappa)\}$, and let $nK\ge\kappa\LL$. With the step size $\eta=\LL/(\mu nK)$, for every fixed order, every dimension and every start,
\[F(x^K)-F(x^*)\le(4\LL^4+1)\,\frac{LG^2}{\mu^2}\cdot\frac{\kappa^2}{K^4}.\]
\end{theorem}

\begin{theorem}[orders that change]\label{thm:change}
Let $\sqrt\kappa\le K\le\kappa$ with $K$ even, $\LL=\max\{1,2\ln((\mu D/G)^2K^2/\kappa)\}$, $nK\ge\kappa\LL$ and $\eta=\LL/(\mu nK)$. For every choice of an order in each epoch, the average of $F(x^k)-F(x^*)$ over $k=K/2,\dots,K-1$ is at most $27.5\,\LL^4(LG^2/\mu^2)\,\kappa^2/K^4$. The same bound holds for $F$ at the mean of these points and for the best of them.
\end{theorem}

\begin{theorem}[the logarithm]\label{thm:log}
Let $\kappa\ge4$, $\mu D/G\ge\max\{\kappa,e^4\}$, $\LL_0=\frac14\ln(\mu D/G)$, $n\ge79$ and $\LL_0\sqrt\kappa\le K\le\kappa$. There are components on $\R^4$ as above and a start at distance $\sqrt2D$ from $x^*$ such that every constant step size leaves
\[F(x^K)-F(x^*)\ge5\cdot10^{-7}\,\LL_0^4\,\frac{LG^2}{\mu^2}\cdot\frac{\kappa^2}{K^4}.\]
\end{theorem}

For random reshuffling with a constant step size, it is shown in \cite{S} that the square of a logarithm in the error of the last iterate is necessary, for starts at a given distance and sufficiently many epochs. Theorem~\ref{thm:log} concerns a fixed order and $\LL_0\sqrt\kappa\le K\le\kappa$, with the fourth power.

Table~\ref{tab} shows the resulting worst-case order. It is the largest error over all components as above and all starts with $|x_0-x^*|\le D$, for the best constant step size, where $K\ge2$, $\kappa\ge2$, $\mu D/G$ is at least a constant times $\sqrt\kappa$ and $nK\ge\kappa\max\{1,\ln((1+\mu D/G)\max\{1,K^2/\kappa\})\}$. Logarithms of $\kappa$, $K$ and $\mu D/G$ are left out.

\begin{table}[ht]
\centering
\begin{tabular}{@{}llll@{}}
\toprule
Epochs & Previous best upper bound & Order & Sources\\
\midrule
$K\le\sqrt\kappa$ & $LG^2/\mu^2$ & $LG^2/\mu^2$ & Section~\ref{sec:fixed}; \cite{KCY}\\
$\sqrt\kappa\le K\le\kappa$ & $(LG^2/\mu^2)\,\kappa/K^2$ & $(LG^2/\mu^2)\,\kappa^2/K^4$ & Theorem~\ref{thm:fixed}; \cite{KCY}\\
$K\ge\kappa$ & $LG^2/(\mu^2K^2)$ & $LG^2/(\mu^2K^2)$ & \cite{KCY}\\
\bottomrule
\end{tabular}
\caption{Worst-case order of $F(x^K)-F(x^*)$ for a fixed order of the components, up to logarithms.}\label{tab}
\end{table}

\paragraph{Idea.} With a constant step size the iterates approach a periodic orbit. The earlier proof bounds the distance of this orbit from $x^*$ and multiplies its square by $L/2$. This loses a factor, since the distant part of the orbit lies in directions in which $F$ is flat. We keep a term that is dropped there: the Bregman divergences of the components. Their average over one period is at most $L(n\eta)^2G^2/2$. At a common point this average would be $F-F(x^*)$. On the orbit each component is evaluated at a different point, and the change between these points is of order $n\eta G(1+n\eta L)$, even if all of them are much farther from $x^*$. No products of matrices appear.

\paragraph{Scope.} The results are for function values; the bound for $|x^K-x^*|^2$ is not improved. For the last iterate with orders that change between epochs, the upper bound from \cite{MKR} is not improved for $\sqrt\kappa<K<\kappa$. Some condition on $nK$ is needed for distant starts: for $f_i=F=\mu x^2/2+Ly^2/2$, the start $(D,D)$ and $\kappa\ge4$, every constant step size leaves at least $(\mu/2)e^{-8nK/\kappa}D^2$. To our knowledge Theorems~\ref{thm:fixed} to~\ref{thm:log} are new.

\section{Fixed order}\label{sec:fixed}

Write $g_i=\nabla f_i(x^*)$, so $\sum_ig_i=0$, and
\[D_i(x)=f_i(x)-f_i(x^*)-\ip{g_i}{x-x^*}.\]
$D_i$ is convex and $L$-smooth with minimum $0$ at $x^*$. Hence
\begin{enumerate}[(a)]
\item $|\nabla D_i(x)|^2\le2LD_i(x)$;
\item $\ip{\nabla D_i(x)}{x-x^*}\ge D_i(x)+|\nabla D_i(x)|^2/(2L)$, since the left side is $D_i(x)$ plus the Bregman divergence of $D_i$ at $x^*$ from $x$, and $\nabla D_i(x^*)=0$;
\item $D_i(x)\le2D_i(y)+L|x-y|^2$, by smoothness at $y$, (a), and $\sqrt{2LD_i(y)}\,r\le D_i(y)+Lr^2/2$;
\item the average of $D_i(x)$ over $i$ is $F(x)-F(x^*)$.
\end{enumerate}
Property (c) also holds for $F-F(x^*)$ in place of $D_i$. Let $S=n\eta$ and $s=LS$.

\begin{lemma}[periodic orbit]\label{lem:orbit}
Let $0<\eta\le1/L$. The map of one epoch has a unique fixed point $z_0$. Let $z_i=z_{i-1}-\eta\nabla f_i(z_{i-1})$, so $z_n=z_0$. Then
\begin{enumerate}[(1)]
\item $\frac1n\sum_iD_i(z_{i-1})\le LS^2G^2/2$;
\item $|z_0-z_i|\le SG(1+s)/2$ for all $i$;
\item $F(z_0)-F(x^*)\le LS^2G^2(1+(1+s)^2/4)$;
\item $|z_0-x^*|\le G/\mu$.
\end{enumerate}
\end{lemma}
\begin{proof}
Each step contracts by the factor $1-\eta\mu$, so there is a unique fixed point. Step $i$ moves $x^*$ by at most $\eta G$, so the largest distance $m$ of the orbit from $x^*$ satisfies $m\le(1-\eta\mu)m+\eta G$. This is (4).

Let $p_i=-\eta(g_1+\dots+g_i)$. Then $p_0=p_n=0$ and $|p_i|\le\eta G\min\{i,n-i\}\le SG/2$. Put $y_i=z_i-x^*-p_i$ and $h_i=\nabla D_i(z_{i-1})$. Then $y_i=y_{i-1}-\eta h_i$ and $y_n=y_0$. Write $D_i$ for $D_i(z_{i-1})$. By (b), (a) and $\sqrt{2LD_i}\,q\le D_i/2+Lq^2$ with $q=SG/2$,
\begin{align}
|y_i|^2-|y_{i-1}|^2&=-2\eta\ip{h_i}{z_{i-1}-x^*}+2\eta\ip{h_i}{p_{i-1}}+\eta^2|h_i|^2\notag\\
&\le-2\eta D_i-\frac\eta L|h_i|^2+\eta D_i+\frac{\eta LS^2G^2}2+\eta^2|h_i|^2\notag\\
&\le-\eta D_i+\frac{\eta LS^2G^2}2 .\label{step}
\end{align}
Summed over the period, the left side vanishes. This gives (1).

For (2), $y_0-y_i$ is the sum of $\eta h_j$ over $j\le i$, and also minus the sum over $j>i$. So its norm is at most half of $\eta\sum_j|h_j|$. By (a), the Cauchy--Schwarz inequality and (1), $\eta\sum_j|h_j|\le S\sqrt{2L\cdot LS^2G^2/2}=S\,s\,G$. Add $|p_i|\le SG/2$.

For (3), by (d), (c), (1) and (2), $F(z_0)-F(x^*)=\frac1n\sum_iD_i(z_0)$ is at most
\[\frac2n\sum_iD_i(z_{i-1})+L\max_i|z_0-z_{i-1}|^2\le LS^2G^2+LS^2G^2\frac{(1+s)^2}4 .\qedhere\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
For every $0<\eta\le1/L$, the contraction and (4) give $|x^K-z_0|\le e^{-\eta\mu nK}(D+G/\mu)$. Property (c) for $F$ between $x^K$ and $z_0$ and (3) give
\begin{equation}\label{general}
F(x^K)-F(x^*)\le2LS^2G^2\Bigl(1+\frac{(1+s)^2}4\Bigr)+Le^{-2\eta\mu nK}\Bigl(D+\frac G\mu\Bigr)^2 .
\end{equation}
Let $\eta=\LL/(\mu nK)$, which is at most $1/L$ exactly if $nK\ge\kappa\LL$. Then $S=\LL/(\mu K)$ and $s=\LL\kappa/K\ge1$, so $1+(1+s)^2/4\le2s^2$. The first term is at most $4L^3S^4G^2=4\LL^4(LG^2/\mu^2)\kappa^2/K^4$. By the choice of $\LL$, $e^{-\LL}(1+\mu D/G)\le\kappa/K^2$, so the second term is at most $(LG^2/\mu^2)\kappa^2/K^4$.
\end{proof}

\paragraph{The other ranges, and the lower bounds in Table~\ref{tab}.} For every $K$ with $nK\ge\kappa\LL$ and $\LL=\max\{1,\ln(1+\mu D/G)\}$, the step size $\LL/(\mu nK)$ gives $|x^K-x^*|\le e^{-\LL}D+G/\mu\le2G/\mu$, so $F(x^K)-F(x^*)\le2LG^2/\mu^2$. For $K\ge\kappa$ and $\LL=\max\{1,\ln((1+\mu D/G)K)\}$, \eqref{general} gives the order $LG^2/(\mu^2K^2)$ up to logarithms, which is known.

The lower bound of \cite[Theorem 3.3]{KCY} covers the range $K\le\kappa/(16\pi)$. By \cite[Theorem 4.1]{KCY} one has the lower bound $c\,LG^2/(\mu^2K^2)$ for $K\ge\kappa$. For $2\le K\le\kappa$ apply the latter with the smaller smoothness constant $L''=\mu K\le L$, whose condition number is $K$. The instance is also $L$-smooth, and the error is at least
\[c\,\frac{L''G^2}{\mu^2K^2}=c\,\frac{G^2}{\mu K}=c\Bigl(\frac K\kappa\Bigr)^3\frac{LG^2}{\mu^2}\cdot\frac{\kappa^2}{K^4}.\]
For $K\ge\kappa/(16\pi)$ this is the order in the table.

\section{Orders that change between epochs}

\begin{proof}[Proof of Theorem~\ref{thm:change}]
In the following, $\eta\le1/L$. The bound \eqref{step} holds in every epoch, since $p_0=p_n=0$ for every order. Let $\overline D_k$ be the average Bregman term in epoch $k$. Then
\[S\,\overline D_k\le|x^k-x^*|^2-|x^{k+1}-x^*|^2+\frac{LS^3G^2}2 .\]
As in Lemma~\ref{lem:orbit}(2), now with the full sum, every point of the epoch is within $S\sqrt{2L\overline D_k}+SG/2$ of $x^k$. So by (c) and (d)
\[F(x^k)-F(x^*)\le2\overline D_k+L\Bigl(4LS^2\overline D_k+\frac{S^2G^2}2\Bigr)=(2+4s^2)\overline D_k+\frac{LS^2G^2}2 .\]
Sum over the second half of the epochs and divide by $K/2$. By the recursion for the distance in \cite[inequality (21)]{KCY}, $|x^{K/2}-x^*|^2\le e^{-\eta\mu nK/2}D^2+LS^2G^2/\mu$. So the average in the theorem is at most
\[(2+4s^2)\Bigl(\frac2{SK}\Bigl(e^{-\eta\mu nK/2}D^2+\frac{LS^2G^2}\mu\Bigr)+\frac{LS^2G^2}2\Bigr)+\frac{LS^2G^2}2 .\]
With $\eta=\LL/(\mu nK)$ we have $s\ge1$, $2/(SK)=2\mu/\LL\le2\mu$ and $2+4s^2\le6s^2$. So this is at most $15.5\,Ls^2S^2G^2+12\,s^2\mu e^{-\LL/2}D^2$. The choice of $\LL$ gives $\mu e^{-\LL/2}D^2\le LS^2G^2$, and $Ls^2S^2G^2=\LL^4(LG^2/\mu^2)\kappa^2/K^4$. The mean of the points is covered by convexity.
\end{proof}

\section{The logarithm for distant starts}

\begin{lemma}\label{lem:rot}
Let $\kappa\ge4$, $L'=L/2$, $n\ge3$ and $\delta=2\pi/n$. Let $f_1(x,y)=\mu x^2/2+L'y^2/2-Gx$, and let $f_i$ be $f_1$ rotated by the angle $(i-1)\delta$. If $\eta\le2/L$ and $s\ge8\pi^2/n$, the fixed point $w$ of the epoch map satisfies
\[|w|\ge\frac{S^2L'G}{2(S^2\mu L'+4\pi^2)} .\]
\end{lemma}
\begin{proof}
In a frame that is turned by $\delta$ after each step, every step has the form $w\mapsto w-\eta(\hh w-Ge_1)$ with $\hh=\mathrm{diag}(\mu,L')$. So $w$ solves $(R_\delta-I+\eta\hh)w=\eta Ge_1$ with the rotation $R_\delta$. Let $c=1-\cos\delta$. The determinant is
\[\Delta=(\eta\mu-c)(\eta L'-c)+\sin^2\delta=\eta^2\mu L'-c\eta(\mu+L')+2c,\]
which is positive because $\eta(\mu+L')\le\frac32$, and the first coordinate of $w$ is $\eta G(\eta L'-c)/\Delta$. Now $2c\le\delta^2=4\pi^2/n^2\le\eta L'$, so $\eta L'-c\ge\eta L'/2$ and $\Delta\le\eta^2\mu L'+4\pi^2/n^2$. Multiply numerator and denominator by $n^2$. The solution is the fixed point, as the epoch map is a contraction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:log}]
Let $F$ be the sum, in separate coordinates, of $\mu x^2/2$ with start $D$, the instance of Lemma~\ref{lem:rot} with start $0$, and $Lv^2/2$ with start $D$. In the first and the last part all components are equal. Put $B=\LL_0^4(LG^2/\mu^2)\kappa^2/K^4$. Since $K\ge\LL_0\sqrt\kappa$, $B\le LG^2/\mu^2=\kappa G^2/\mu\le GD$.
\begin{itemize}
\item If $\eta>2/L$, then $|v|$ does not shrink, and the error is at least $LD^2/2\ge GD/2$.
\item If $\eta\le2/L$ and $\eta\mu nK\le\LL_0$, then $\eta\mu\le\frac12$, and the error is at least $(\mu/2)e^{-4\LL_0}D^2=GD/2$.
\item If $\eta\le2/L$ and $\eta\mu nK\ge\LL_0\ge1$, then $S\ge S_0=\LL_0/(\mu K)$ and $s\ge\LL_0\kappa/K\ge1\ge8\pi^2/n$. The start $0$ gives $|x^K|\ge(1-1/e)|w|$ in the second part. The bound of Lemma~\ref{lem:rot} increases with $S$, and $S_0^2\mu L'=\LL_0^2\kappa/(2K^2)<4\pi^2$, so $|w|\ge S_0^2LG/(32\pi^2)$. The error in this part is
\[\frac{\mu+L'}4|x^K|^2\ge\frac L8\Bigl(1-\frac1e\Bigr)^2\frac{S_0^4L^2G^2}{(32\pi^2)^2}\ge5\cdot10^{-7}B .\qedhere\]
\end{itemize}
\end{proof}

For $K\le\kappa$ the logarithm in Theorem~\ref{thm:fixed} is at most $\ln((1+\mu D/G)\kappa)\le2\ln(1+\mu D/G)$ in the setting of Theorem~\ref{thm:log}. So for $nK\ge\kappa\LL$ the two bounds agree up to an absolute constant factor, logarithms included. For starts near $x^*$ the power of the logarithm is open.

\section*{Numerical checks}
A script that checks Lemmas~\ref{lem:orbit} and~\ref{lem:rot} and the bound in the proof of Theorem~\ref{thm:change} on families with quadratic and piecewise quadratic components is in the folder
\begin{center}\url{https://github.com/ssenge/LAIF/tree/main/laif/incremental-gradient-few-epochs}.\end{center}

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.


\begin{thebibliography}{9}
\bibitem{KCY} Y.~Kim, J.~Cha, C.~Yun. Incremental gradient descent with small epoch counts is surprisingly slow on ill-conditioned problems. \emph{International Conference on Machine Learning}, 2025. arXiv:2506.04126.
\bibitem{MKR} K.~Mishchenko, A.~Khaled, P.~Richt\'arik. Random reshuffling: simple analysis with vast improvements. \emph{Advances in Neural Information Processing Systems}, 2020. arXiv:2006.05988.
\bibitem{S} Y.~Shmalo. The logarithmic factor in the tuned constant-step rate of random reshuffling. 2026. doi:10.5281/zenodo.24143483.
\end{thebibliography}
\end{document}